\documentclass[11pt,letterpaper]{article}
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,hypertexnames=false]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\title{The order of a Sukhatme permutation}
\author{Christopher D. Long}
\date{1 December 2026}
\hypersetup{pdftitle={The order of a Sukhatme permutation},pdfauthor={Christopher D. Long}}
\hypersetup{allcolors=blue!50!black}
\begin{document}
\maketitle
\begin{abstract}
For the Luce permutation with rates $n,n-1,\ldots,1$, the logarithm of
its order obeys the classical Erd\H{o}s--Tur\'an central limit theorem
with center $\tfrac12(\log n)^2$ and variance asymptotic to $(\log n)^3/3$.
Truncating at original cycle length $n^t$ gives Brownian motion at time
$t^3$. Both results hold for monotone terminal rates satisfying two-sided
power bounds. The proof conditions on a uniform permutation of paths.
The physical length of a cycle is the sum of the path lengths it contains.
A prefix and a suffix of a random ordering of the paths bound the
probability of repeated prime-power factors in distinct physical cycles.
This gives a mean-square comparison with the uniform log product under
a bound on average path length alone. For fixed power rates we also
obtain the joint Gaussian limit of total cycle count and log order.
\end{abstract}

\section{Permutation order for ordinary Sukhatme weights}
Give label $i$ an independent exponential clock of rate $n+1-i$. Listing
the labels in increasing order of their clocks gives the ordinary
Sukhatme permutation $\sigma_n$. Its inverse has the same cycle lengths.
Write $O_n$ for the order of $\sigma_n$, the least common multiple of its
cycle lengths, and let $L=\log n$. Chatterjee, Diaconis and Kim ask for
the distribution of permutation order on p.~140 of \cite{CDK}. For a
uniform permutation the classical answer for its logarithm is due to
Erd\H{o}s and Tur\'an \cite{ET}. For Luce permutations with uniformly bounded
rate ratios, scalar and functional extensions appear in \cite{Comparable,Functional}.
A sharp Berry--Esseen bound and a first Edgeworth expansion in the comparable-rate class are given in \cite{Sharp}. For ordinary Sukhatme rates the ratio grows as $n$, so those bounded-ratio results do not cover the law proved here.

\begin{theorem}\label{thm:main}
For ordinary Sukhatme weights, as $n\to\infty$,
\begin{align}
 \mathbb E\log O_n&=\tfrac12 L^2+O(L\log L),&
 \Var(\log O_n)&=\tfrac13 L^3+O(L^{5/2}\log L),\label{eq:moments}\\
 \frac{\log O_n-\tfrac12 L^2}{\sqrt{L^3/3}}
 &\ \Longrightarrow\ \mathcal N(0,1).&&\label{eq:main}
\end{align}
The same limit holds after centering by the exact mean of $\log O_n$.
Let $Q_n(t)$ be the log least common multiple of original cycle lengths
at most $n^t$, with empty least common multiple one. For a standard
Brownian motion $B_0$,
\[
 \left(\frac{Q_n(t)-\tfrac12 t^2 L^2}{\sqrt{L^3/3}}\right)_{0\le t\le1}
 \Longrightarrow (B_0(t^3))_{0\le t\le1}
 \quad\text{in }D([0,1])\text{ with the }J_1\text{ topology}.
\]
All assertions also hold when the rate of label $n+1-a$ is
$\lambda_a$ satisfying the monotonicity and two-sided power condition
\eqref{eq:order-power-ratios}. In particular $\lambda_a=a^\gamma$ is
allowed for every fixed $\gamma>0$.
\end{theorem}

For ordinary weights the expected cycle count is asymptotic to $1.6408032948\ldots\,L$ \cite{Total}. The additional
short cycles near the slow end change the cycle count on its leading
scale. Their contribution to log order is small even on the much finer
fluctuation scale in \eqref{eq:main}. Section~\ref{sec:joint} gives the
joint law of these two statistics.

A marked-clock construction from \cite{Marks,Total} represents the
cycles hitting the marks by a conditionally uniform permutation of paths.
The order depends on the sums of their positive integer lengths. For
example, two paths of lengths two and three in a contracted two-cycle
make an original cycle of length five. The arithmetic estimates in
Section~\ref{sec:weighted-order} apply to any deterministic path weights
of bounded average. The remaining cycles are controlled by dyadic
estimates from \cite{Total}. Cycle-weighted permutation laws \cite{Storm}
and the Bernoulli sieve \cite{GIM} give other settings for order limit
theorems, with different laws for the cycle sizes.

\section{The contribution of cycles avoiding the marks}
\label{sec:order-unmarked}

Write $a=n+1-i$ for the terminal coordinate of label $i$. Let
$\lambda_a>0$ be its rate and let $X_a$ be independent exponentials with
these rates. Assume $\lambda_a$ is nondecreasing in $a$, and for some
fixed $C\ge1$ and $0<\alpha\le\beta$ assume
\begin{equation}\label{eq:order-power-ratios}
 C^{-1}(j/i)^\alpha\le \lambda_j/\lambda_i\le C(j/i)^\beta,
 \qquad 1\le i\le j\le n.
\end{equation}
All constants below may depend on $C,\alpha,\beta$. The rates may depend
on $n$. In particular, the conclusions hold when $\lambda_a=a^\gamma$
for any fixed $\gamma>0$, including ordinary Sukhatme rates $\gamma=1$.

Given the clocks, mark each label red independently with probability
$\tfrac13\exp[-(\lambda_n-\lambda_a)X_a]$. The terminal permutation maps $a$ to $1+\#\{b:X_b>X_a\}$. Reversal of labels and ranks, and inversion if needed, preserve every cycle length. The marked subdensity is
$\tfrac13\lambda_a e^{-\lambda_n x}\,dx$. Thus the red indicators are
independent, with probabilities $\lambda_a/(3\lambda_n)$, and the marked
clocks have one common rate. Denote the number of red labels by $N$.
For $a\ge n/2$, inequality \eqref{eq:order-power-ratios} gives
$\lambda_a/\lambda_n\ge 2^{-\beta}/C$. Hence $\mathbb EN\ge c n$ and
$\mathbb P(N<c' n)\le e^{-c''n}$ for suitable positive constants.
Conditioning on the red labels, the labeled clocks outside them and the
ordered unlabeled red clocks gives a uniform bijection from the red
labels to their target ranks. Deleting their outgoing edges and contracting
the resulting paths yields a uniform permutation of $N$ paths with fixed
positive integer vertex counts. The sum of those counts is at most $n$.
The cycle lengths obtained by adding the counts along its cycles are the
\emph{physical} lengths of the original cycles meeting red.

\begin{proposition}\label{prop:order-unmarked}
Let $O$ be the permutation order, and let $O_{\rm red}$ be the least
common multiple of the physical lengths of cycles meeting red, with empty
least common multiple one. For $L=\log n$ and $\Delta=\log(O/O_{\rm red})$,
\[
 \mathbb E\Delta=O\big(((1+L)\log(2+L))^{1/2}\big),\qquad
 \|\Delta\|_2=O\big(((1+L)\log(2+L))^{2/3}\big).
\]
\end{proposition}

\begin{proof}
Let $D_{>t}$ count cycles of physical length greater than $t$ containing no
red label. We use the following bounds for $t\ge1$:
\begin{equation}\label{eq:order-unmarked-tail}
 \mathbb E D_{>t}\le C_1(1+L)/t,\qquad
 \|D_{>t}\|_2\le C_1(1+L)/\sqrt t .
\end{equation}
For the linear weights these are Proposition~2.3 of
\cite{Total}. The shell and bulk estimates are Lemmas~2.1 and~2.2 there. The proofs of
Theorem~5.1 and Corollary~5.2 there extend these estimates to power rates
and to \eqref{eq:order-power-ratios}, respectively. The latter proof
establishes the shell estimates before it uses any fixed-length limit.
We give the applicability details since no fixed-length limit is assumed
here.

In the shell $h/2<\max C'\le h$ with integer $h\le n/2$, use auxiliary
common-rate $\lambda_h$ marks on $a\le h$. At time $M/\lambda_h$, the
expected number of surviving clocks is at most
\[
 h\left(\varepsilon+e^{-M\varepsilon^\beta/C}
                +\int_1^\infty e^{-(M/C)x^\alpha}\,dx\right).
\]
Indeed split the labels at $\varepsilon h$ and $h$, and compare the final
decreasing sum to its integral. Choosing $\varepsilon$ small and then
$M$ large makes this at most $h/8$. Except with probability $O(e^{-ch})$
there are at most $h/2$ surviving clocks, so the source targeting the
maximum of each shell cycle has clock at most $M/\lambda_h$ and chance
at least $e^{-M}$ of an auxiliary mark. Conversely, at time $m/\lambda_h$
with $m>0$ small, each of the first $2h$ labels has survival probability
at least $\exp(-m C2^\beta)>3/4$. A positive fraction of the labels
in $[h/2,h]$ are both auxiliary marked and below that time except with
probability $O(e^{-ch})$: each independent event has probability
$(\lambda_a/\lambda_h)(1-e^{-m})\ge (2^{-\beta}/C)(1-e^{-m})$.
Except with the same exponentially small probability, these labels have
targets greater than $h$.

In the conditional uniform permutation of auxiliary paths, this supplies
at least $ch$ forbidden paths touching a label above $h$, and the total
physical weight of allowable paths is at most $h$. For $s=1,2$, distinct
specified allowable paths belong to different cycles avoiding all $F$
forbidden paths with probability $F!/(F+s)!$, by restricting a uniform
permutation to these $F+s$ items. Mark one weighted path in each selected
cycle of length greater than $t$. Dividing by $t^s$ bounds the conditional
falling factorial count by $[F!/(F+s)!](h/t)^s$. The conditional detection
probability at the source targeting the maximum is at least $e^{-sM}$
for $s$ distinct cycles. Consequently the unconditional factorial moments
are $O_s(t^{-s})$: the exceptional costs $O_s(h^s e^{-ch})$ are absorbed
when $h>t$, and when $h\le t$ the count is zero.

For $\max C'>h_*$, with $h_*$ the largest dyadic integer at most $n/2$,
use mutually exclusive red and blue marks at rate $\lambda_n$, giving each
color the original conditional red probability. At time $M/\lambda_n$ the
same survivor bound applies with $h=n$, and $h_*>n/4$ for large $n$.
Off an exponentially rare event the predecessor of the maximum has clock
at most $M/\lambda_n$. Given all clocks and the red set, on red-free
cycles each such predecessor has conditional probability at least
$e^{-M}/3$ of being blue, independently for distinct cycles. In the
path permutation on both colors, forbid paths ending at red. There are
$N\ge c'n$ forbidden paths except with exponentially small probability,
and total allowable weight is at most $n$. The same argument gives
$O_s(t^{-s})$ factorial bounds in the bulk for red-free cycles of length
above $t$. The small-shell counts dominate their red-free subcounts.
Since $Y^2=(Y)_2+Y$, each of the $O(1+L)$ dyadic shells and the bulk
has expected count $O(1/t)$ and $L^2$ norm $O(t^{-1/2})$. Summing and
using the triangle inequality proves \eqref{eq:order-unmarked-tail}.

Let $\psi(u)=\log\operatorname{lcm}(1,\ldots,\lfloor u\rfloor)$.
Chebyshev's bound gives $\psi(u)=O(u)$. For $2\le u\le n$, every
prime-power factor newly contributed by lengths at most $u$ is covered
by this least common multiple. A pointwise upper bound for the remaining
contribution is the sum of the logs of the individual long lengths. Thus
\[
 0\le\Delta\le\psi(u)+(\log u)D_{>u}+\int_u^n D_{>t}\,\frac{dt}{t}.
\]
By \eqref{eq:order-unmarked-tail}, this gives for $p=1,2$
\[
 \|\Delta\|_p\le C_p\{u+(1+L)(1+\log u)u^{-1/p}\}.
\]
Choose $u=((1+L)\log(2+L))^{p/(p+1)}$, enlarged to two if necessary.
\end{proof}

\section{The order of the permutation after path contraction}
\label{sec:weighted-order}

An original cycle meeting the red labels has physical length equal to
the sum of the lengths of its paths. Divisibility of this sum need
not agree with divisibility of the number of paths. The next bound
controls the resulting arithmetic discrepancy under a uniform
permutation of paths of arbitrary positive integer lengths.

\begin{lemma}[Cycles with prescribed physical masses]
\label{lem:weighted-cycle-masses}
Give the $N\ge1$ items of a uniform permutation $U$ positive integer
weights $w_1,\ldots,w_N$ with sum $W$ and average $\bar w=W/N$.
Write $w(C)=\sum_{i\in C}w_i$ for the mass of a cycle, and $C_k$
for the number of cycles of mass $k$. For all $k,l\ge1$,
\[
 \mathbb E C_k\le\frac{\bar w}{k},\qquad
 \mathbb E\!\sum_{C\ne C'}
       \mathbf 1_{\{w(C)=k,\ w(C')=l\}}
 \le\frac{\bar w^2}{kl},
\]
where the sum is over ordered pairs of distinct cycles. In particular,
the second inequality bounds $\mathbb E[C_k(C_k-1)]$ when $k=l$.
\end{lemma}

\begin{proof}
Arrange the weights in an independent uniform random order
$Y_1,\ldots,Y_N$, permuting their labels even when some weights agree.
Set $S_r=\sum_{i=1}^rY_i$ and $T_s=\sum_{i=N-s+1}^N Y_i$.
A prescribed set of $r$ labels forms a cycle with probability
$(r-1)!(N-r)!/N!$. Counting sets gives
\[
 \mathbb E C_k=\sum_{r=1}^N\frac{\mathbb P(S_r=k)}r .
\]
Exchangeability within the first $r$ positions gives
$k\,\mathbb P(S_r=k)/r=\mathbb E[Y_1\mathbf 1_{\{S_r=k\}}]$.
The positive partial sums hit $k$ at most once. Summing over $r$
therefore gives $k\mathbb E C_k\le\mathbb E Y_1=\bar w$.

For $N\ge2$, two specified disjoint sets of sizes $r,s$ both form
cycles with probability $(r-1)!(s-1)!(N-r-s)!/N!$. Thus the expected
ordered-pair count is
\[
 \sum_{\substack{r,s\ge1\\r+s\le N}}
       \frac{\mathbb P(S_r=k,T_s=l)}{rs}.
\]
Given the two disjoint label sets occupying the first $r$ and last
$s$ positions, the two orders within them are independently uniform.
Consequently
\[
 \frac{kl}{rs}\mathbb P(S_r=k,T_s=l)
   =\mathbb E[Y_1Y_N\mathbf 1_{\{S_r=k,\ T_s=l\}}].
\]
The prefix and suffix sums can each hit their target at most once,
including when $r+s=N$. The resulting bound on the sum, multiplied
by $kl$, is
\[
 \mathbb E[Y_1Y_N]
   =\frac{W^2-\sum_i w_i^2}{N(N-1)}\le\bar w^2,
\]
by Cauchy--Schwarz. When $N=1$ the ordered-pair count vanishes.
\end{proof}

Write $P_w=\prod_C w(C)$ and $O_w=\operatorname{lcm}_C w(C)$.
If $\bar w\le\kappa$, then with $H=1+\log W$,
\begin{equation}\label{eq:weighted-lcm-loss}
 \mathbb E\log(P_w/O_w)=O_\kappa\big(H\log(eH)\big).
\end{equation}
Indeed, put $M_d=\sum_{j\le W/d} C_{jd}$ and
$h_m=\sum_{j=1}^m j^{-1}$. For $2\le d\le W$,
Lemma~\ref{lem:weighted-cycle-masses} gives
\[
 \mathbb E M_d\le\frac{\bar w}{d}h_{\lfloor W/d\rfloor},
 \qquad
 \mathbb E[M_d(M_d-1)]
       \le\frac{\bar w^2}{d^2}h_{\lfloor W/d\rfloor}^2 .
\]
For the von Mangoldt function $\Lambda$, prime factorization gives
$\log(P_w/O_w)=\sum_{d=2}^W\Lambda(d)(M_d-1)_+$.
Bound $(M_d-1)_+$ by $M_d$ for $d\le H$ and by $M_d(M_d-1)/2$ for
$d>H$. Since $h_{\lfloor W/d\rfloor}\le H$, the expected loss is at
most
\[
 \bar w H\sum_{2\le d\le H}\frac{\Lambda(d)}d
   +\tfrac12\bar w^2 H^2\sum_{d>H}\frac{\Lambda(d)}{d^2}.
\]
The elementary Chebyshev estimate $\sum_{d\le x}\Lambda(d)=O(x)$
and partial summation bound the two sums by $O(\log(eH))$ and
$O(1/H)$, respectively. This proves \eqref{eq:weighted-lcm-loss}.

Let $P_0=\prod_C |C|$ be the product of the cycle cardinalities of
$U$, so $O_0=\operatorname{ord}U$. Exchangeability and Jensen's
inequality also give
\begin{equation}\label{eq:physical-log-inflation}
 0\le\mathbb E\log(P_w/P_0)
   =\sum_{r=1}^N\frac1r\mathbb E\log(S_r/r)
   \le h_N\log\bar w .
\end{equation}

\begin{proposition}[A comparison in mean square]\label{prop:comparison}
For deterministic path weights with $W/N\le\kappa$, a uniform permutation
of the $N$ paths satisfies, with $H=1+\log W$,
\[
 \|\log(P_w/O_w)\|_2=O_\kappa(H\log(eH)),\qquad
 \|\log(P_w/P_0)\|_2=O_\kappa(H).
\]
In particular $\|\log O_w-\log P_0\|_2=O_\kappa(H\log(eH))$.
\end{proposition}
\begin{proof}
Put $D=H^{10}$ and let $E$ be the event that two distinct
cycles have masses divisible by some prime power $d>D$.
The ordered-pair bound of Lemma~\ref{lem:weighted-cycle-masses} gives
$\mathbb P(E)\le C_\kappa H^2\sum_{d>D}d^{-2}=O_\kappa(H^2/D)$.
The log product is at most $H K(U)$, where $K(U)$ counts all cycles
of the uniform permutation. Its factorial moments satisfy
$\mathbb E(K(U))_s\le h_N^s$ by counting ordered disjoint cycles.
Thus $\|\log P_w\|_4=O(H^2)$, and the $L^2$ norm of
$\mathbf1_E\log P_w$ is $O_\kappa(H^2(H^2/D)^{1/4})=O_\kappa(1)$.

Off $E$, all duplicated prime factors, counted at each prime-power level,
are bounded by the additive statistic $Z=\sum_{k\le W} f(k) C_k$ with
$f(k)=\sum_{d\mid k,\,d\le D}\Lambda(d)$. Since $f(k)\le\log k\le H$,
\[
 A_1=\sum_{k\le W}\frac{f(k)}k
 \le H\sum_{d\le D}\frac{\Lambda(d)}d=O(H\log(eH)),\qquad
 \mathbb E Z^2\le\kappa H A_1+\kappa^2 A_1^2 .
\]
The last inequality separates one cycle from two distinct cycles via
Lemma~\ref{lem:weighted-cycle-masses}. This proves the first assertion.

For the second, write $R_C=w(C)/|C|\ge1$. For cycles of cardinality
$r$ the diagonal sum in $\mathbb E(\sum_C\log R_C)^2$ contributes at
most $c\sum_{r\le N}r^{-1}\mathbb E(S_r/r)=O_\kappa(H)$, since
$(\log x)^2\le c x$ for $x\ge1$. For two distinct cycles of
cardinalities $r,s$, bound the product of logs by the product of ratios.
The cycle-index formula in Lemma~\ref{lem:weighted-cycle-masses} gives
the upper bound
\[
 \sum_{r+s\le N}\frac1{rs}\mathbb E\frac{S_r T_s}{rs}
 \le \kappa^2 h_N^2,
\]
because distinct entries of the random weight order have product
expectation at most $\bar w^2$. This proves the result.
\end{proof}

\section{The scalar limit and its moments}\label{sec:scalar}
Set $P_0=1$ when $N=0$. On $N\ge\eta n$ for a fixed sufficiently small
$\eta>0$, the marked paths have average length at most $1/\eta$.
Propositions~\ref{prop:order-unmarked} and~\ref{prop:comparison} therefore
give, on the common marked-clock construction,
\begin{equation}\label{eq:coupling}
 \|\log O_n-\log P_0\|_2=O(L\log L).
\end{equation}
Indeed the marked bound applies conditionally on the path information,
and the red-free increment bound applies unconditionally. On the event
$N<\eta n$ each log product or log order is at most $n$ and this
event has exponentially small probability. Applying the mean-square
bound with unit weights also allows $\log P_0$ in \eqref{eq:coupling}
to be replaced by the log order of the same contracted permutation.

For a uniform permutation on $m$ items let $Y_m$ be the log product
of its cycle cardinalities. Standard cycle enumeration gives
\[
 \begin{aligned}\mathbb E Y_m&=\sum_{j\le m}\frac{\log j}{j}
   =\tfrac12(\log m)^2+O(1),\\
 \Var Y_m&=\sum_{j\le m}\frac{(\log j)^2}j
 -\sum_{\substack{i,j\le m\\i+j>m}}\frac{\log i\log j}{ij}
 \\&=\tfrac13(\log m)^3+O((1+\log m)^2).\end{aligned}
\]
For the last estimate the sum of $1/(ij)$ over $i+j>m$ is bounded:
if $i\le m/2$ its inner harmonic sum is $O(i/m)$, the range $j\le m/2$
is symmetric, and the two larger indices give a bounded sum. The
one-dimensional estimates follow by integral comparison with the
eventually decreasing summands.

Conditional on the path information, $\log P_0$ has the law of $Y_N$.
Uniformly over $\eta n\le m\le n$, its mean differs from $L^2/2$ by
$O(L)$ and its variance differs from $L^3/3$ by $O(L^2)$. Mixing
adds $O(L^2)$ to the variance from the conditional mean, with an
exponentially small tail. Together with \eqref{eq:coupling} and the
triangle inequality for the standard deviations, this proves
\eqref{eq:moments}. The classical uniform log-order central limit law
\cite{ET} applies conditionally along any such sequence of sizes
$m$, and thus uniformly in this range at each continuity point.
The change from $\log m$ to $L$ costs $O(L)$ in the center and a
relative $O(1/L)$ in the scale. The comparison to the contracted
log order now proves \eqref{eq:main} by Slutsky's theorem. The mean
estimate permits exact-mean centering.

\section{Order truncated at the original cycle length}
\label{sec:physical-functional-order}
For $0\le t\le1$ define
\[
 Q_n(t)=\log\operatorname{lcm}\{|C|: C\text{ an original cycle},\
                                     |C|\le n^t\},
 \qquad \operatorname{lcm}(\varnothing)=1 .
\]
Here $|C|$ is the physical length before contraction.
Under the assumptions of the preceding order comparison, including
the ordinary and fixed-power Sukhatme rates, in $D([0,1])$ with its
usual $J_1$ topology one has
\begin{equation}
 \label{eq:physical-functional-order}
 \left(\frac{Q_n(t)-\tfrac12t^2(\log n)^2}
              {\sqrt{(\log n)^3/3}}\right)_{0\le t\le1}
       \ \Longrightarrow\ (B_0(t^3))_{0\le t\le1},
\end{equation}
where $B_0$ is standard Brownian motion.

\begin{proof}
Write $L=\log n$ and work first conditionally on the path information,
on $N\ge\eta n$. The average path weight is at most $1/\eta$.
In the uniform permutation $U_N$, write $j(C)$ for a cycle's number
of paths and $w(C)$ for their total physical weight; hence
$w(C)\ge j(C)$. Compare $Q_n(t)$ with
$Y_N(t)=\sum_{j(C)\le n^t}\log j(C)$. Raising the summand on a
retained cycle from $\log j(C)$ to $\log w(C)$ costs, uniformly in $t$,
at most the full log inflation. Its conditional $L^2$ norm is $O(L)$
by Proposition~\ref{prop:comparison}. Passing from any partial weighted
product to its least common multiple costs at most the full additive
discrepancy, of conditional $L^2$ norm $O(L\log L)$ by the same proposition:
each prime-power duplicate count is monotone in the retained set.
Adding the red-free cycles costs at most their full sum of log lengths
$\int_1^n D_{>u}\,du/u$, whose unconditional $L^2$ norm is $O(L)$
by \eqref{eq:order-unmarked-tail} and Minkowski's inequality.

It remains to account for cycles with $j(C)\le n^t<w(C)$.
By exchangeability
$\mathbb E[\sum_C w(C)/j(C)\mid\text{path information}]=
\bar w h_N=O(L)$.
On an event of conditional probability $1-O(L^{-8})$,
all ratios $w(C)/j(C)$ are at most $L^9$. On this good event the lost
cardinalities belong to $(n^t/L^9,n^t]$ for each $t$.
For a check uniform over $t$, cover these intervals in logarithmic
coordinates by intervals $[b,b+\lceil9\log L\rceil+2]$ with integer
left endpoints $0\le b\le\lceil L\rceil$, ignoring negative log
cardinalities. Each such interval has harmonic mass
$\sum_{j:\log j\text{ in the interval}}1/j\le9\log L+O(1)$.
If $Z$ is its uniform-permutation cycle count and $H$ its harmonic
mass, counting ordered disjoint cycles gives
$\mathbb E(Z)_p\le H^p$ for all $p$, hence $\mathbb E e^Z\le
\exp((e-1)H)$. If $Z_*$ is the maximum of these $O(L)$ counts,
then $\mathbb P(Z_*>x)\le\min(1,\exp(C\log L-x))$ by summation
and Markov's inequality. In particular $\|Z_*\|_2=O(\log L)$.
The lost log sum on the good event is at most $LZ_*$ uniformly.
On its complement, H\"older's inequality gives a conditional $L^2$
cost at most $L\|K(U_N)\|_4\,O(L^{-8})^{1/4}=O(1)$:
the uniform cycle count has $\|K(U_N)\|_4=O(L)$ by its first four
factorial moments. All these bounds are uniform for
$\eta n\le N\le n$. On $N<\eta n$ the deterministic bound $2n$
on $|Q_n(t)-Y_N(t)|$ suffices, since the exceptional probability is
exponentially small. Consequently
\[
 \left\|\sup_{0\le t\le1}|Q_n(t)-Y_N(t)|\right\|_2=O(L\log L).
\]

For completeness, take the classical uniform-permutation theorem of
DeLaurentis and Pittel \cite{DeLaurentisPittel}: the number of cycles
with cardinality at most $m^s$, centered by $s\log m$ and scaled by
$\sqrt{\log m}$, converges to a standard Brownian motion $W(s)$ in
$D([0,1])$. Stieltjes integration by parts shows that the centered
partial log product at these cardinalities, scaled by
$(\log m)^{3/2}$, converges to
$sW(s)-\int_0^s W(u)\,du=\int_0^s u\,dW(u)$.
The map is continuous at continuous paths. Given $N=m\in[\eta n,n]$
the upper time corresponding to $n^t$ is
$s=\min(1,tL/\log m)$, with $\sup_t|s-t|=O(1/L)$ and
$\log m/L=1+O(1/L)$. The deterministic partial-product centers
$\tfrac12s^2(\log m)^2$ and $\tfrac12 t^2 L^2$ differ uniformly by
$O(L)$, including beyond the last contracted cardinality. Thus the
conditional weak convergence holds along every such sequence of $m$,
and hence also after mixing over $N$. The centered physical process
has the same continuous limit by the supremum bound above.
With the factor $\sqrt3$, the Gaussian integral has covariance
$\min(s,t)^3$, as asserted in \eqref{eq:physical-functional-order}.
In addition,
\[
 \sup_{s,t\in[0,1]}\left|
 \operatorname{Cov}(Q_n(s),Q_n(t))-\tfrac13\min(s,t)^3 L^3
 \right|=O(L^{5/2}\log L).
\]
Indeed, conditional on $N=m\ge\eta n$, put
$x_u=\min(m,\lfloor n^u\rfloor)$.
The covariance of the two additive log sums is the diagonal
sum $\sum_{j\le x_{s\wedge t}}(\log j)^2/j$ up to an error at most
$L^2\sum_{i,j\le m,\,i+j>m}1/(ij)=O(L^2)$, while their conditional
means $\sum_{j\le x_u}(\log j)/j$ differ from $\tfrac12u^2L^2$ by
$O(L)$ uniformly. The total covariance identity, exponentially small
exceptional probability, and Cauchy--Schwarz with the $L^2$ comparison
give the display.
\end{proof}

\section{Joint fluctuations with the total cycle count}\label{sec:joint}
Let $K_n$ be the total number of original cycles, including fixed points.
For fixed $\gamma>0$ set $d=\Gamma(1+1/\gamma)$ and
\[
 p_\gamma(x)=\gamma d^\gamma e^{\gamma x}\exp(-d^\gamma e^{\gamma x}),
 \qquad B_\gamma=\sum_{r\ge1}\frac{p_\gamma^{*r}(0)}{r}.
\]
Here $p^{*r}$ denotes $r$-fold convolution.
The series converges by \cite[Theorems~1.1 and~5.1]{Total}.
\begin{theorem}\label{thm:joint}
For $\lambda_a=a^\gamma$ one has
\[
 \left(\frac{K_n-(1+B_\gamma)L}{\sqrt L},\,
       \frac{\log O_n-L^2/2}{L^{3/2}}\right)
 \Longrightarrow \mathcal N_2\!\left(0,
   \begin{pmatrix}1+B_\gamma&1/2\\1/2&1/3\end{pmatrix}\right).
\]
In particular $\Cov(K_n,\log O_n)\sim L^2/2$ and the correlation tends
to $\sqrt{3}/(2\sqrt{1+B_\gamma})$.
\end{theorem}
\begin{proof}
Let $D$ be the number of red-free cycles. It is determined by the path
information. The total count is exactly $D+K(U_N)$. For a uniform
permutation the count process in \cite{DeLaurentisPittel} and the
integration by parts above imply joint convergence of the normalized
count and log product to $(W(1),\int_0^1 u\,dW(u))$ for a single
Brownian motion $W$. Its covariance entries are $1,1/2,1/3$.
Conditional on the path information this applies with $m=N$, the center
$L$ for the count, and $L^2/2$ for the log product. The conditional
characteristic functions converge to deterministic Gaussian values
uniformly for $\eta n\le m\le n$ by the deterministic-sequence
criterion above.

By \cite[Theorems~1.1 and~5.1]{Total},
$(K_n-(1+B_\gamma)L)/\sqrt L$ converges to $\mathcal N(0,1+B_\gamma)$.
At each fixed $z$, condition the characteristic function on the path
information. Up to $o(1)$ it equals the characteristic function of
$(D-B_\gamma L)/\sqrt L$ times $e^{-z^2/2}$. Division by that nonzero
factor gives the residual limit $\mathcal N(0,B_\gamma)$. The same
conditioning with the two-dimensional characteristic function of the
uniform pair gives joint convergence of the residual and that pair to
independent limits. Adding the residual to the count, and using
\eqref{eq:coupling} for the order, proves the stated bivariate law.

The centered and normalized count has second moment tending to
$1+B_\gamma$ by the same companion theorems. Equations \eqref{eq:moments}
give the corresponding convergence to $1/3$ for the normalized log order.
The squares are uniformly integrable by convergence in distribution
and convergence of these moments. Since $2|xy|\le x^2+y^2$, the products
are uniformly integrable as well. This gives the claimed covariance and
correlation limits.
\end{proof}

\paragraph{Scope and provenance.}
The results concern the typical logarithm of the permutation order.
Determining a second-order centering term or the asymptotics of the
arithmetic mean of the order itself requires additional estimates.
OpenAI Codex generated the new proof and manuscript and assisted its
internal checks. The finite checks and earlier Luce manuscripts are
documented in the accompanying repository audit.

\end{document}